\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,linktoc=all]{hyperref}
\hypersetup{pdftitle={The spatial rank of the diagonal unitary twirl},pdfauthor={Eren Ercan}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{question}{Question}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\eps}{\varepsilon}
\newcommand{\ket}[1]{\lvert #1\rangle}

\newcommand{\1}{\mathbf 1}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\poly}{poly}
\newcommand{\go}[2]{\hyperref[#1]{#2~\ref*{#1}}}
\newcommand{\thm}[1]{\go{#1}{Thm.}}
\newcommand{\prop}[1]{\go{#1}{Prop.}}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\title[Spatial rank of the diagonal unitary twirl]{The spatial rank of the diagonal unitary twirl}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{18 December 2026}

\begin{document}
\begin{abstract}
We determine the minimum matrix product bond dimension of the $k$-copy diagonal unitary twirl when the copies are grouped by physical site. Across any cut supporting at least $k$ basis words on each side, the rank is the number $B_k$ of uniform block permutations on $k$ letters. An expansion by equality constraints gives the upper bound. The coefficients are all nonzero, so the incidence matrix of refinement gives a matching minor. We determine $\log B_k$ up to $o(k)$ and evaluate averaged measurement records in polynomial bit time for $k=O(\log n/\log\log n)$ on $n$ qubits with polynomial bond dimension in the prescribed order.
\end{abstract}
\maketitle
\advance\abovedisplayskip by -1pt
\advance\belowdisplayskip by -1pt
\tableofcontents

\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.272\textwidth}>{\raggedright\arraybackslash}Xl@{}}
\toprule
\textsc{Hypotheses}&\textsc{Conclusion}&\textsc{Result / proof}\\
\midrule
At least $k$ words per side & Spatial rank $B_k$, attained by a common representation on the entire chain & \thm{rank}\,\textperiodcentered\,\hyperref[pf:rank]{p.~\pageref*{pf:rank}}\\
Growing copy count & $\log B_k=2k\log k-2k\log\log k+O(k)$, with the linear term determined & \thm{growth}\,\textperiodcentered\,\hyperref[pf:growth]{p.~\pageref*{pf:growth}}\\
Explicit spatial data & Averaged probabilities and conditional sampling for partial records & \thm{eval}\,\textperiodcentered\,\hyperref[pf:eval]{p.~\pageref*{pf:eval}}\\
Relative moment bounds & Control after every common positive filter & \prop{stability}\,\textperiodcentered\,\hyperref[pf:stability]{p.~\pageref*{pf:stability}}\\
\bottomrule
\end{tabularx}
\end{center}

\section{A shared diagonal unitary}

Apply the same random diagonal unitary to $k$ registers, each with $n$ qubits. The input registers may already be entangled. If every basis word acquires an independent uniform phase, a matrix entry survives averaging precisely when its ket words and bra words agree as multisets. Whether two complete words agree can be tested one site at a time. The difficulty is that a pairing that certifies equality need not be unique.

For two copies with ket words $a,b$ and bra words $c,d$, the surviving entries have indicator
\[
 \1_{a=c}\1_{b=d}+\1_{a=d}\1_{b=c}-\1_{a=b=c=d}.
\]
The subtraction counts four equal words once. Each of these three terms factors over all sites. All three are necessary. The expansion below is minimal at every order.

\subsection{The averaging operation}
Let $U=\diag(z_x)$ in the computational basis, with $|z_x|=1$. The $k$-copy twirl is the channel
\[
 \mathcal D_k(X)=\E[U^{\otimes k} X(U^\dagger)^{\otimes k}].
\]
We require the same balanced moments as independent uniform phases, as in the theory of diagonal designs \cite{NKM,IM}. Equivalently the channel is entrywise multiplication by
\begin{equation}\label{eq:mask}
 M_k(\mathbf x,\mathbf y)=
 \1\{\text{each word occurs equally often in $\mathbf x$ and $\mathbf y$}\}.
\end{equation}
This follows by taking the expectation of $\prod_j z_{x_j}\bar z_{y_j}$. A single random time also gives this law in the long-time mean if the spectrum has distinct sums on distinct $k$-multisets. Integrating each exponential in the time variable proves the assertion. For example, take the logarithms of distinct Lucas numbers of even indices at least eight. A primitive prime of $F_{2j}=F_jL_j$ at the largest index $j$ of any proposed multiplicative dependence rules it out \cite[Theorem~2.4]{Pong}.

Group the $2k$ bits of each physical site together. Across a cut, regard $M_k$ as a matrix indexed by all left bit data and all right bit data. Its rank is the minimum number of terms separated across that cut. Embedding the bit indicators as diagonal matrix units of the local superoperator is injective on both sides, so the same rank is the operator Schmidt rank of the channel. A matrix product representation of bond $D$ writes the tensor as a product of local matrices between boundary vectors with intermediate dimensions at most $D$.

\section{The rank and its equality constraints}

Call the ket slots positive and the bra slots negative. A partition of the $2k$ labelled slots is balanced if each block has the same number of positive and negative slots. These are the uniform block permutations of Aguiar and Orellana \cite{AO}. If $m_j$ blocks contain $j$ slots of each sign, ordering positive and negative slots separately and then forgetting the orders inside blocks and between equally sized blocks gives their number
\begin{equation}\label{eq:bk}
 B_k=\sum_{\substack{m_1,\ldots,m_k\ge0\\\sum j m_j=k}}
 \frac{(k!)^2}{\prod_j(j!)^{2m_j}m_j!}.
\end{equation}

\begin{theorem}\label{rank}
The channel $\mathcal D_k$ has a matrix product representation with bond $B_k$. At every cut with at least $k$ possible words on each side, its spatial rank is $B_k$. The same statement holds for its output on $k$ registers prepared in the uniform plus state.
\end{theorem}

For a balanced partition $\pi$ let $C_\pi$ require word equality inside every block, allowing different blocks to coincide. Introduce the formal series
\[
 F(z)=\sum_{j\ge0}\frac{z^j}{(j!)^2},\qquad
 \log F(z)=\sum_{j\ge1}\frac{\kappa_j z^j}{(j!)^2}.
\]
The first six coefficients $\kappa_j$ are $1,-1,4,-33,456,-9460$.

\begin{lemma}\label{expansion}
The mask has the expansion
\begin{equation}\label{eq:exp}
 M_k=\sum_{\pi\ {\rm balanced}}\left(\prod_{B\in\pi}
       \kappa_{|B|/2}\right) C_\pi .
\end{equation}
Every coefficient in this sum is nonzero.
\end{lemma}
\begin{proof}
Partition all slots by equality of their given words. A contributing $\pi$ refines this partition. If an equality class is unbalanced it admits no balanced refinement. Otherwise each class can be refined independently. In a class with $j$ slots per sign, the sum of the weights of its refinements is
\[
 (j!)^2[z^j]\exp\left(\sum_{l\ge1}\frac{\kappa_l z^l}{(l!)^2}\right)=1 .
\]
The coefficient formula follows by expanding the exponential and using the multiplicity count in \eqref{eq:bk}. This proves \eqref{eq:exp}.

To prove nonvanishing, use $zF''+F'=F$. For $G=zF'/F=\sum_{j\ge1}g_j z^j$ we obtain $zG'=z-G^2$, hence
\[
 g_1=1,\qquad jg_j=-\sum_{i=1}^{j-1}g_i g_{j-i}\quad(j\ge2).
\]
All products at a given step have the same sign by induction. Thus $(-1)^{j-1}g_j>0$. The conclusion follows from $g_j=j\kappa_j/(j!)^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rank}]\phantomsection\label{pf:rank}
Each $C_\pi$ factors into one equality test per site. Carry the same partition index along the chain by diagonal matrices and put the coefficient in a boundary vector. This proves the simultaneous upper bound.

For each balanced $\sigma$ choose left words whose equality classes are precisely $\sigma$, using at most $k$ distinct words. Make an independent analogous choice on the right. The resulting square submatrix of the flattening is
\[
 Z\,\diag\left(\prod_{B\in\pi}\kappa_{|B|/2}\right) Z^{\mathsf T},
 \qquad Z_{\sigma,\pi}=\1\{\pi\text{ refines }\sigma\}.
\]
A refinement order makes $Z$ triangular with diagonal one. Lemma~\ref{expansion} makes the middle matrix invertible. Finally, the input density matrix of uniform plus registers is constant and nonzero entrywise, so its twirled state is a scalar multiple of the mask.
\end{proof}

\begin{center}\small
\begin{tabular}{@{}rrrrrrrrr@{}}\toprule
$k$&1&2&3&4&5&6&7&8\\\midrule
$B_k$&1&3&16&131&1496&22482&426833&9934563\\\bottomrule
\end{tabular}
\end{center}

\section{Growth with the number of copies}

\begin{theorem}\label{growth}
With natural logarithms,
\[
 \log B_k=2k\log k-2k\log\log k+(\log4-2)k+o(k).
\]
Consequently if $k=(c+o(1))\log n/\log\log n$ with fixed $c>0$, then $B_k=n^{2c+o(1)}$.
\end{theorem}
\begin{proof}\phantomsection\label{pf:growth}
Equation \eqref{eq:bk} gives $\sum_{k\ge0}B_k z^k/(k!)^2=\exp(F(z)-1)$. For $x\ge0$ we have $F(x)\le e^{2\sqrt x}$ by comparing with the square of the exponential series. Take $2\sqrt x=\log k-\log\log k$. Positivity gives
\[
 \log B_k\le2\log(k!)-k\log x+k/\log k.
\]
Stirling's formula yields the upper estimate, including the linear term.

For the lower bound take $j=\lfloor(\log k)/2\rfloor$, $m=\lfloor k/j\rfloor$ and $a=k-mj$. Use $m$ blocks of size $j$ per sign and a residual block of size $a$ per sign when $a>0$. This single contribution is
$(k!)^2/((j!)^{2m}m!(a!)^2)$. Since
\[
 2m\log(j!)=2k\log j-2k+o(k),\qquad
 \log(m!)=2k+o(k),\qquad \log(a!)=o(k),
\]
the lower estimate agrees.
\end{proof}

\section{Simulation in the spatial representation}

For a preparation $\rho$ and effect $E$ put $W(\mathbf x,\mathbf y)=
\rho_{\mathbf x,\mathbf y}E_{\mathbf y,\mathbf x}$. Thus the desired probability is
\[
 p=\sum_{\mathbf x,\mathbf y}M_k(\mathbf x,\mathbf y)W(\mathbf x,\mathbf y).
\]
All dependence on the preparation and record is in $W$.

\begin{theorem}\label{eval}
Suppose $W$ is given in matrix product form of maximum bond $\chi$ in the site order of Section~1, with explicit complex rational entries of total bit length $L$. The probability $p$ is computable in
\[
 B_k\,4^k\poly(n,k,\chi,L)
\]
bit operations. If $\chi,L$ grow polynomially in $n$, this is polynomial for $k=O(\log n/\log\log n)$.
\end{theorem}
\begin{proof}\phantomsection\label{pf:eval}
For each $\pi$ in \eqref{eq:exp}, sum each local matrix of $W$ over the assignments of its $2k$ bits satisfying the equality test for $\pi$. Multiply these site matrices and apply the endpoints. Multiply by the coefficient of $\pi$ and add. To enumerate the partitions, choose the block of the first unused positive slot, including equally many negative slots, then recurse. Every partial choice extends, giving polynomial overhead per partition.

For each site clear the real and imaginary denominators once across all its entries. Their product over sites has bit length $O(L)$. A single numerator along a path has polynomial bit length. The summation over at most $4^{kn}\chi^{n+1}$ paths adds $O(kn+(n+1)\log(\chi+1))$ bits. The identity $F'=F(\log F)'$ gives
\[
 \kappa_j=1-\sum_{a=1}^{j-1}\binom{j-1}{a-1}\binom ja\kappa_a .
\]
Expanding the logarithm by compositions bounds the bit lengths by $O(j\log(j+1))$. All partitions use the same cleared denominator, so summing and applying these integer weights has the claimed cost.
\end{proof}

Partial records, local changes of basis and entangled inputs or effects are permitted whenever the combined $W$ is available at that cost. The parameter $\chi$ refers to the combined representation. Separate copy bonds can multiply. If joint and marginal records have this access, division evaluates conditional probabilities for positive events. When each prefix has polynomially many possible next outcomes, construct their joint counts and use the resulting rational conditional probabilities for sampling. A uniform draw below an integer denominator by rejection from a power of two takes fewer than two trials in expectation. This permits direct conditioning on a prescribed positive prefix.

\subsection{Stability of a positive record}
For each multiset $\omega$ let $\Pi_\omega$ project onto its ordered tuples. For a shared phase pattern write $z_\omega$ for the product on that multiset and $G_{\omega\eta}=\E z_\omega\bar z_\eta$. The independent phase average has $G=I$.
\begin{proposition}\label{stability}
If $(1-\eps)I\preceq G\preceq(1+\eps)I$ with $0\le\eps<1$, every positive output, also after a common positive filter, lies between $1-\eps$ and $1+\eps$ times its ideal value in positive order. Each positive conditional probability is bounded by its ideal value times $(1-\eps)/(1+\eps)$ and $(1+\eps)/(1-\eps)$ from below and above respectively.
\end{proposition}
\begin{proof}\phantomsection\label{pf:stability}
The map $X\mapsto\sum_{\omega,\eta}G_{\omega\eta}\Pi_\omega X\Pi_\eta$ is completely positive for positive semidefinite $G$ by a rank-one decomposition. Apply this to both differences in the assumed order, then take the same positive observations. Divide the resulting bounds on the joint and marginal masses.
\end{proof}

\section{Four partial records on 256 qubits}

Prepare four fresh registers in $((3\ket0+4\ket1)/5)^{\otimes n}$ and use the same diagonal evolution on each. Measure in the $X$ basis. Seek all plus outcomes in registers one and four. In register two leave site zero unread, and in register three leave site one unread, seeking plus on every other site. Use a phase law matching moments through order four.

At a read site every entry of the plus projector is $1/2$. At an unread site the identity projector forces equality of that copy's two bits. For the first $k$ records start with a balanced partition $\pi$ and merge the two slots of any unread copy at the given site only. If the resulting classes have sizes $a_1,\ldots,a_l$, the integer numerator for that site is $V_\pi(i,k)=\prod_j(3^{a_j}+4^{a_j})$. Each class chooses a common bit. Writing $V_\pi(2,k)$ for a fully read site, we obtain for $n\ge2$ and $1\le k\le4$
\[
 p_{1:k}=
 \frac{\sum_{\pi}(\prod_{B\in\pi}\kappa_{|B|/2})
 V_\pi(0,k)V_\pi(1,k)V_\pi(2,k)^{n-2}}
 {25^{nk}\,2^{nk-\min(2,k-1)}} .
\]
The numerator needs only three local evaluations per partition.

\Needspace{12\baselineskip}
At $n=256$, integer summation and rational division give the following rounded values.

\begin{center}\small
\begin{tabular}{@{}lr@{}}\toprule
Quantity & Value\\\midrule
First three records & $7.6021269823076384\cdot10^{-231}$\\
All four records & $2.3104973276310135\cdot10^{-307}$\\
Fourth given the first three & $3.0392774719604304\cdot10^{-77}$\\
Fourth with a fresh draw & $2^{-256}$\\
Ratio of conditional to fresh probability & $3.5192428825020693$\\\bottomrule
\end{tabular}\end{center}

For a check, on four labels all entries in \eqref{eq:exp} agreed with direct multiset equality at orders one to four, covering respectively 16, 256, 4096 and 65536 entries. The square submatrices in Theorem~\ref{rank} agreed with their integer incidence factorizations and had numerical ranks $1,3,16,131$. For $n=2,3,4$ and each prefix, the formula above agreed as a rational number with summing ordered ket lists and their distinct permutations on the bra, enforcing the unread equalities directly.

\section{An open question}
\begin{question}
For fixed $0<\eps<1$, how does the least bond dimension of a completely positive approximation to $\mathcal D_k$ grow with $k$ if both relative inequalities in Proposition~\ref{stability} are required on every positive record, uniformly in $n$?
\end{question}
The incidence minor determines the rank for equality. A relative approximation permits perturbations on the multiset space. The question asks how much compression these perturbations admit while preserving all positive measurements.

\bibliographystyle{amsplain}
\bibliography{02-Spatial-rank-of-diagonal-averages}
\end{document}